\documentclass[11pt,a4paper]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[a4paper,margin=1.03in,headheight=14pt]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{microtype}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={Fractional packings and path tightness for hypergraph counts in birth and death processes},pdfauthor={Rui Hao}}
\newtheorem{theorem}{Theorem}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{lemma}[theorem]{Lemma}
\theoremstyle{definition}
\newtheorem{example}[theorem]{Example}
\newcommand{\PP}{\mathbb P}
\newcommand{\EE}{\mathbb E}
\newcommand{\cH}{\mathcal H}
\newcommand{\capu}{B}
\newcommand{\one}{\mathbf 1}
\newcommand{\R}{\mathbb R}
\newcommand{\Exp}{\operatorname{Exp}}
\newcommand{\HH}{\mathsf H}
\newcommand{\FF}{\mathsf F}
\newcommand{\pree}{\preccurlyeq}
\newcommand{\sume}{\sum_{e\in\cH}}
\newcommand{\Z}{\mathbb Z}
\newcommand{\inc}{\subseteq}
\numberwithin{equation}{section}
\allowdisplaybreaks[1]
\title[Fractional packings and path tightness]{Fractional packings and path tightness for hypergraph counts in birth and death processes}
\author{Rui Hao}
\dedicatory{\upshape This is the thirty-seventh paper in the series \emph{Complex Geometry of Integers}.}
\date{}
\begin{document}
\begin{abstract}
A type can have many individuals, each with its own lifetime.
A copy of an edge of a finite multipartite hypergraph consists of one living individual of each prescribed type.
We estimate the probability that no copy occurs during a time interval of length \(T\).
A nonempty partial edge of reference mass \(v\) and total rate \(R\) has capacity \(v(1+TR)\).
For fixed edge size, the negative logarithm of the avoidance probability is comparable to the maximum fractional packing subject to these capacities, uniformly in all rates, masses and window lengths.
Truncating the packing value at one gives a two-sided estimate of the hitting probability.
Birth and death intensities may depend on the entire population within fixed multiplicative bounds.
Under bounded expected extensions with respect to the reference masses, the packing value on edges containing a fast type characterizes Skorokhod \(J_1\) tightness of both the copy count and its parity.
Without any bound on extensions we characterize tightness of counts
under the full intensity assumptions and tightness of residues
modulo each fixed integer \(m\ge2\) under independent dynamics. A separate
packing estimates the probability of detecting a jump under
independent thinning, uniformly in the modulus.
The fast-edge criterion has an explicit form for bipartite graphs
under bounded extensions.
An application separates fixed-time stability from path tightness for sparse encounters observed through signed sums.
\end{abstract}
\maketitle

\section{The packing and the path criterion}

Consider a matching of \(10{,}000\) disjoint pairs. Each endpoint carries
an independent stationary population with immigration rate \(r/100\)
and death rate \(r\) per individual. Its mean size is \(1/100\) for
every \(r\). A pair is occupied when both endpoints are nonempty.
The total count sums the products of the two population sizes over
all pairs. Set \(r=1/100\) except at the left endpoints specified below.

\smallskip
\noindent\textbf{A snapshot misses most encounters.}
Give \(100\) left endpoints rate \(100\). At any fixed time the
probability that at least one of these \(100\) pairs is occupied is
about \(0.985\%\). Over the unit interval the probability of seeing
at least one such pair lies between \(46.65\%\) and \(47.33\%\).
In the sequence of Example~\ref{ex:tame}, the first probability tends
to zero and the second tends to \(1-\exp(-(1-e^{-1}))\), about \(46.854\%\).

\smallskip
\noindent\textbf{A large mean jump count with mostly constant paths.}
Now give just one left endpoint rate \(10^6\) and leave all other
rates at \(1/100\). The total count on all \(10{,}000\) pairs jumps
about \(199.04\) times on average over the unit interval. Yet with
probability greater than \(95\%\) it stays constant throughout, possibly at a nonzero value.
A single long-lived individual at the slow endpoint can account
for many jumps as the fast population changes (Example~\ref{ex:div}).

\smallskip
A rare individual can support many successive copies of the same edge.
The expected number of copies seen during a time interval then overstates the chance of seeing even one.
Counting the individuals that can support the copies gives a second upper bound.
For edges of size \(k\), every nonempty subtuple gives such a bound.
We prove that a single finite linear program estimates the probability of a hit when hits are rare and the exponential cost of avoiding a hit when hits are frequent.
Its comparison constants depend only on \(k\) and two intensity bounds.
We then use the same program to detect rapid pairs of jumps, including jumps visible through the parity of the total count.

\subsection{Population dynamics}
Let \(V_1,\ldots,V_k\) be disjoint finite sets of types, \(k\ge 2\), and put \(V=\bigcup_i V_i\).
Each \(x\in V\) has reference mass \(\nu_x>0\) and rate \(r_x>0\).
The stationary continuous-time Markov chain \(X\) on \(\Z_{\ge0}^{V}\) has transitions
\[
 n\longmapsto n+\mathbf e_x \quad\text{at rate } b_x(n),
 \qquad
 n\longmapsto n-\mathbf e_x \quad\text{at rate } n_x d_x(n).
\]
Here \(\mathbf e_x\) is the coordinate unit vector. The second transition requires \(n_x>0\).
For fixed constants \(0<a\le b<\infty\) assume
\begin{equation}\label{eq:bounds}
 a r_x\nu_x\le b_x(n)\le b r_x\nu_x,\qquad
 a r_x\le d_x(n)\le b r_x .
\end{equation}
Only single births and deaths occur. All individuals of a given type have the same instantaneous death rate.
Both bounds hold uniformly over the population vector.
The chain may be nonreversible.
We give a stationary construction in Section~\ref{sec:poisson}.

A hypergraph \(\cH\inc V_1\times\cdots\times V_k\) specifies the allowed type tuples.
At time \(t\) the number of living copies is
\[
 N_{\cH}(t)=\sume\prod_{x\in e}X_x(t).
\]
We identify a tuple with its set of types since the parts are disjoint.
Distinct copies may use different individuals of the same type.

\subsection{Subtuple constraints}
Write \(u\pree e\) for a subtuple on a subset of the parts, and set
\[
 \nu(u)=\prod_{x\in u}\nu_x,\qquad R(u)=\sum_{x\in u}r_x,\qquad
 \capu_T(u)=\nu(u)(1+T R(u)).
\]
For \(T>0\) define
\begin{equation}\label{eq:packing}
 \FF_T(\cH)=\max\left\{\sume m_e \ \middle|\
 m_e\ge0,\quad
 \sum_{e\in\cH,\ e\supseteq u}m_e\le\capu_T(u)
 \text{ for each nonempty subtuple }u\right\}.
\end{equation}
The constraints include full edges. The empty family has value zero.
The dual minimizes \(\sum_{u\ne\varnothing}\capu_T(u)z_u\) over nonnegative weights with
\(\sum_{\varnothing\ne u\pree e}z_u\ge1\) for every \(e\in\cH\).
Thus the program uses at most \((2^k-1)|\cH|\) subtuple constraints.
Neither the stationary distribution nor the transition matrix enters the program.

\begin{theorem}[Avoidance and hitting probabilities]\label{thm:hit}
Under \eqref{eq:bounds}, for every \(T>0\),
\begin{equation}\label{eq:void}
 -\log\PP\left\{N_{\cH}(t)=0\text{ for all }0\le t\le T\right\}
 \asymp_{k,a,b}\FF_T(\cH).
\end{equation}
In particular,
\begin{equation}\label{eq:hit}
 \PP\left\{\sup_{0\le t\le T} N_{\cH}(t)>0\right\}
 \asymp_{k,a,b} 1\wedge \FF_T(\cH).
\end{equation}
Both comparisons hold for arbitrary positive masses and rates.
\end{theorem}

Here and below a subscript on \(\asymp\) lists the permitted dependencies of both comparison constants.
Changing time by a factor of \(T\) multiplies all rates \(r_x\) by \(T\), so the proof uses \(T=1\).
We write \(B=B_1\) and \(\FF=\FF_1\).

For the path result consider a sequence indexed by \(n\), with common \(k,a,b\).
We suppress \(n\) in quantities for a single system.
Define
\begin{equation}\label{eq:degrees}
 D(u)=\sum_{e\in\cH,\ e\supseteq u}\nu(e\setminus u),\qquad
 \HH=D(\varnothing)=\sume \nu(e).
\end{equation}
We assume that for some fixed \(D_0<\infty\),
\begin{equation}\label{eq:degreebound}
 D(u)\le D_0\qquad (0\le |u|<k)
\end{equation}
in every system.
This bounds the expected number of extensions of prescribed individuals in independent Poisson populations of means \(\nu_x\).
Write \(\cH_{>L}=\{e\in\cH\mid\max_{x\in e}r_x>L\}\).

\begin{theorem}[Path tightness]\label{thm:tight}
Under \eqref{eq:bounds} and \eqref{eq:degreebound} the following statements are equivalent.
\begin{enumerate}
\item The counts \(N_{\cH_n}\) are tight in \(D([0,1],\R)\) with the Skorokhod \(J_1\) topology.
\item The processes \((-1)^{N_{\cH_n}}\) are tight in the same topology.
\item The fast edges satisfy
\begin{equation}\label{eq:tail}
 \lim_{L\to\infty}\sup_n\FF\big((\cH_n)_{>L}\big)=0.
\end{equation}
\end{enumerate}
More precisely, for \(L\ge4\), the probability of two unit jumps of the count at distinct times in \([1/4,3/4]\) at distance at most \(1/L\) is at least
\[
 c(k,a,b,D_0)\big(1\wedge\FF(\cH_{>L})\big)
\]
for a strictly positive constant \(c(k,a,b,D_0)\).
\end{theorem}

The lower bound requires only the bounds on \(D(u)\) for \(1\le |u|<k\).
The bound on \(\HH\) ensures compact containment for the counts after removing the fast edges.
Section~\ref{sec:bip} evaluates the fast-edge condition for two parts.
Section~\ref{sec:coarse} applies the criterion to a system in which pairs of opposite charges can disappear from every fixed spatial observation.

Theorem~\ref{thm:unrestricted} in Section~\ref{sec:unrestricted}
removes all degree and mass assumptions for counts, and for every
fixed modulus under independent dynamics. Two additional programs
measure the initial count and the number of jumps.
The latter has the same two-sided bounds for the count and for
each of its residues despite possible cancellation.

\subsection{Relation to earlier work}
The dual of \eqref{eq:packing} is a fractional cover of a family of witnesses.
For a static product law with common inclusion probability \(p\), the costs \(p^{|u|}\) underlie the fractional expectation threshold studied by Frankston, Kahn, Narayanan and Park~\cite{FKNP}.
Their result controls the critical probability with explicit dependence on the maximum witness size.
Campos and Samotij \cite[Proposition~1.1]{CS} already relate the
negative log of static avoidance to the cost of a cover, up to
rank-dependent factors for fixed rank and small common inclusion
probability. The new issues here are the different opportunities
for joint survival, the incidence of a change in a specified part,
and the possibility that two nearby changes cancel upon reduction
modulo an integer.
We keep \(k\) fixed and estimate the logarithm of the avoidance probability at given rates.
The factor \(1+TR(u)\) measures opportunities for the individuals of \(u\) to coexist.
Bachmann and Peccati~\cite{BP} bound lower tails of nonnegative Poisson \(U\)-statistics in terms of the variance.
For its application here, we weight each tuple of life intervals by a fractional packing.
The duration of the shared interval enters a linear variance bound in the packing value.
For the reverse estimate we round the dual cover and bound the probability of avoiding each selected subtuple.
Capacity estimates for occurrence at some time also arise in dynamical percolation.
Khoshnevisan~\cite{Khosh} gives a criterion on general trees in terms of a kernel on the boundary and a set of times.

Jonasson and Steif~\cite{JS} study the number of changes of Boolean functions under independent coordinate dynamics.
Forsstr\"om~\cite{Fors} constructs transitive Boolean functions with tight change counts and divergent expected change counts.
A tight family of jump counts can still have pairs of jumps at arbitrarily small separation.
Example~\ref{ex:tame} exhibits this effect for the parity of a sparse matching count.
Onaran, Bobrowski and Adler~\cite{OBA} obtain functional central limit theorems for local statistics of spatial birth and death processes.
Hirsch, Jahnel and Juh\'asz~\cite{HJJ} study Gaussian and stable limits for edge counts in a dynamic bipartite model with timed interactions.
Our path criterion concerns unscaled counts, arbitrary type rates and state-dependent intensities satisfying \eqref{eq:bounds}.
The proof uses Poisson domination, as in the point process constructions of Kendall and M{\o}ller~\cite{KM}, and the multivariate Mecke formula~\cite[Chapter~4]{LP}.

\section{Poisson bounds and the avoidance probability}\label{sec:poisson}

\subsection{A simultaneous construction}
For each type \(x\), generate a Poisson process of proposed births on the real line of intensity \(b r_x\nu_x\).
Each proposal carries a uniform variable on \([0,1]\) and its own independent Poisson process of proposed deaths, starting at its birth time, of rate \(b r_x\).
Give each proposed death a fresh uniform variable.
All these sources are independent.
Accept a birth if its variable is at most \(b_x(n)/(b r_x\nu_x)\).
Kill an accepted living individual at a proposed death if the variable is at most \(d_x(n)/(b r_x)\).
The vector \(n\) in these tests is the state just before the proposal.

The \emph{upper population} accepts every proposed birth and kills the individual at its first proposed death with variable at most \(a/b\).
The \emph{lower population} accepts only births with variable at most \(a/b\) and kills each such individual at its first proposed death.
By \eqref{eq:bounds} the three populations are nested at all times, with individual identities preserved.
The upper and lower processes each have independent coordinates. The following table gives their parameters, with the death rate measured per individual.
\[
\begin{array}{c|ccc}
 &\text{birth rate}&\text{death rate}&\text{stationary mean}\\ \hline
 \text{upper}&b r_x\nu_x&a r_x&(b/a)\nu_x\\
 \text{lower}&a r_x\nu_x&b r_x&(a/b)\nu_x
\end{array}
\]
The upper population is a stationary ergodic function of the marked Poisson process under integer shifts.
It is empty at any given time with probability \(\exp(-(b/a)\sum_x\nu_x)>0\).
Almost surely there are arbitrarily early integer times when it is empty.
Starting the middle process empty at any such time gives identical paths after the next such time.
This constructs the stationary process from the past.
The construction commutes with time shifts since any earlier empty time gives the same result.
The bounds on births give nonexplosion, and all states communicate by \eqref{eq:bounds}.
Consequently the stationary law is unique.
This argument is applied separately to each finite system.

\subsection{Common lifetimes}
In either comparison process denote the mean population by \(q\nu_x\) and the per-individual death rate by \(d r_x\).
Let \(\mu_x\) be the intensity of the Poisson process of life intervals of type \(x\).
It is the image of \(q d r_x\nu_x\,ds\) times the law of an \(\Exp(d r_x)\) duration under the map to an interval starting at \(s\).
For a nonempty subtuple \(u\) write \(\mu_u=\bigotimes_{x\in u}\mu_x\).
For its specified intervals \(I_x\) put
\[
 J_u=[0,1]\cap\bigcap_{x\in u}I_x,\qquad \ell_u=|J_u|.
\]
Life intervals include their left endpoints and exclude their right endpoints.
Endpoint coincidences have measure zero.

\begin{lemma}\label{lem:interval}
If \(A\) is an interval of length \(v>0\), then
\begin{equation}\label{eq:hitmoment}
 \int \one_{\{A\cap\bigcap_{x\in u}I_x\ne\varnothing\}}\,d\mu_u
 =q^{|u|}\nu(u)(1+d v R(u)).
\end{equation}
For \(A=[0,1]\) we also have
\begin{equation}\label{eq:moment2}
 \int\one_{\{J_u\ne\varnothing\}}(1+R(u)\ell_u)^2\,d\mu_u
 \ \lesssim_{k,a,b}\ B(u).
\end{equation}
\end{lemma}

\begin{proof}
The common interval is present at the left endpoint or begins at the last birth in \(u\).
The former contribution is \(q^{|u|}\nu(u)\).
Each \(x\in u\) contributes \(q^{|u|}\nu(u)d v r_x\) as the last birth, which proves \eqref{eq:hitmoment}.
Integration over one and two times gives
\[
 \int\ell_u\,d\mu_u=q^{|u|}\nu(u),\qquad
 \int\ell_u^2\,d\mu_u=q^{|u|}\nu(u)
 \int_0^1\!\int_0^1\exp(-dR(u)|s-t|)\,ds\,dt.
\]
The double integral is bounded by \(1\wedge (2/(d R(u)))\).
Expanding the square proves \eqref{eq:moment2}.
\end{proof}

\subsection{A weighted second moment}
Fix a feasible packing \(m\) for \(\FF(\cH)\).
Write \(M=\sum_e m_e\), \(m(u)=\sum_{e\supseteq u}m_e\) and \(w_e=m_e/B(e)\).
In a comparison process let
\[
 Z=\sume w_e\sum_{(I_x)_{x\in e}}\one_{\{J_e\ne\varnothing\}},
\]
where the inner sum runs over individual life intervals with the given types.
Each tuple is counted once over the entire window.

\begin{lemma}\label{lem:second}
For either comparison process,
\[
 \EE Z\asymp_{k,a,b} M,\qquad
 \operatorname{Var} Z\lesssim_{k,a,b} M .
\]
\end{lemma}

\begin{proof}
The first estimate follows from \eqref{eq:hitmoment}.
Expand \(Z^2\) according to the individuals common to the two tuples.
Two different individuals of the same type count as distinct in this expansion.
The multivariate Mecke formula gives \((\EE Z)^2\) for the terms without common individuals.

For a nonempty shared subtuple \(u\), fix the intervals of those individuals.
The mean total weight of completions with fresh individuals is
\[
 P_u=\one_{\{J_u\ne\varnothing\}}
 \sum_{e\supseteq u}\frac{m_e}{B(e)}
 q^{k-|u|}\nu(e\setminus u)
 \big(1+d\ell_u R(e\setminus u)\big)
\]
by \eqref{eq:hitmoment}, with the empty completion contributing one before weighting.
The contribution from sharing exactly the individuals of \(u\) is \(\int P_u^2\,d\mu_u\).
Indeed, on the remaining coordinates the factorial moment measures for distinct individuals factor, including for repeated types in the two completions.
The multipartite structure fixes the coordinates of every shared individual.

For \(A_0=R(u)\) and \(A_1=R(e\setminus u)\),
\[
 \frac{(1+A_0)(1+d\ell_u A_1)}{1+A_0+A_1}
 \le 1+d\ell_u(1+A_0)\le (1+d)(1+\ell_u A_0).
\]
It follows that
\[
 P_u\lesssim_{k,a,b}\one_{\{J_u\ne\varnothing\}}\,
 \frac{m(u)}{B(u)}(1+\ell_u R(u)).
\]
By \eqref{eq:moment2} and the packing constraints,
\[
 \int P_u^2\,d\mu_u\lesssim_{k,a,b}
 \frac{m(u)^2}{B(u)}\le m(u).
\]
Each \(m_e\) occurs in exactly \(2^k-1\) of the sums \(m(u)\).
Summing bounds the contribution of all pairs sharing at least one individual.
The remaining terms equal \((\EE Z)^2\), which proves the variance estimate.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:hit}]
Let \(p_0\) denote the avoidance probability in the middle population on \([0,1]\), and put \(M=\FF(\cH)\).
The empty hypergraph gives \(p_0=1\) and \(M=0\).
Assume henceforth that \(\cH\ne\varnothing\), so \(M>0\).

\emph{Upper bound on \(p_0\).}
Use an optimal packing in the lower population.
The event of avoidance in the middle population implies \(Z=0\).
Restrict the Poisson process of typed intervals to those meeting \([0,1]\).
Its intensity is diffuse and finite by \eqref{eq:hitmoment} for singleton types.
With the convention of summing over ordered distinct points, \(Z\) is a Poisson \(U\)-statistic of order \(k\).
Its symmetric kernel takes value \(w_e/k!\) when the types form an edge \(e\) and the intervals intersect in the window, and zero otherwise.
Since \(0\le w_e\le1\), the kernel is bounded and integrable.
The class of finite configurations has full probability, is closed under adding or deleting a point, and the statistic is finite there.
This verifies the regularity condition of Bachmann and Peccati~\cite[Section~5.2]{BP}.
Also \(Z\) has positive mean and vanishes on the event of an empty interval process, so its variance is positive.

Corollary~5.5 of \cite{BP} bounds the lower tail at distance \(s>0\) from the mean by \(\exp(-s^2/(2k^2 V))\), where Proposition~5.7 of the same paper gives \(k^2 V\le k\operatorname{Var}Z\) for this square-integrable statistic.
Taking \(s=\EE Z\) and using Lemma~\ref{lem:second} yields
\[
 p_0\le \PP(Z=0)
 \le\exp\left(-\frac{(\EE Z)^2}{2k\operatorname{Var}Z}\right)
 \le\exp(-c M)
\]
for some \(c=c(k,a,b)>0\).

\emph{Lower bound on \(p_0\).}
Let \(z\) be an optimal dual solution of \eqref{eq:packing} for \(T=1\).
Write \(p=2^k-1\), and select
\(\mathcal U=\{u\ne\varnothing\mid z_u\ge1/p\}\).
Every edge contains a selected subtuple since its \(p\) dual weights sum to at least one.
Linear programming duality gives
\[
 \sum_{u\in\mathcal U} B(u)\le p\sum_{u\ne\varnothing} B(u)z_u=pM .
\]
In the upper population let \(E_u\) be the event that no individuals of types \(u\) coexist as a tuple in the window.
Fix \(x\in u\) and condition on all intervals of the other types in \(u\).
The intervals of type \(x\) that complete at least one such tuple form a Poisson process on a conditionally fixed set.
Write \(\Lambda_u\) for its conditional mean count.
Each interval counted this way completes at least one tuple.
Thus \(\EE\Lambda_u\) is bounded by the expected number of tuples of types \(u\) meeting in the window, at most \(C B(u)\) by \eqref{eq:hitmoment}.
This includes singleton \(u\), for which all intervals meeting the window qualify.
By Jensen's inequality,
\[
 \PP(E_u)=\EE\exp(-\Lambda_u)\ge\exp(-C B(u)).
\]
All \(E_u\) are decreasing events of the upper Poisson interval process.
The Poisson Harris--FKG inequality~\cite[Theorem~20.4]{LP} therefore gives
\[
 p_0\ge\PP\left(\bigcap_{u\in\mathcal U}E_u\right)
 \ge\prod_{u\in\mathcal U}\PP(E_u)
 \ge\exp(-C p M).
\]
Here \(C\) depends only on \(k,a,b\).
These estimates prove \eqref{eq:void}.
The inequalities \((1-\exp(-1))(1\wedge v)\le1-\exp(-v)\le 1\wedge v\) for \(v\ge0\) give \eqref{eq:hit}.
\end{proof}

\section{Two jumps from one fast individual}\label{sec:jumps}

We prove the quantitative assertion of Theorem~\ref{thm:tight} first.
The upper population supplies a bound for the second moment.
A restriction on its proposals makes a pair of jumps unavoidable in the middle process.

\begin{lemma}[Excluding additional copies]\label{lem:exclude}
Fix a proposed tuple of individuals of types \(e\in\cH\), distinguish \(x\in e\), and fix two observation times.
Use the other points of an independent upper population as possible additional individuals.
Suppose \eqref{eq:degreebound} holds for \(1\le |u|<k\).
With probability bounded below by a positive constant depending only on \(k,a,b,D_0\), at neither time is there an alternative copy containing the distinguished individual.
Here an alternative copy may use any subset of the remaining prescribed individuals and at least one additional individual.
All prescribed individuals may be treated as available at both times.
\end{lemma}

\begin{proof}
Fix one time and a proper subset \(u\) of prescribed individuals containing \(x\).
We bound the probability that no completion using only additional individuals on the other parts exists.
Choose one of those parts, say \(V_j\).
Condition on the additional populations on the other parts.
Let \(A\inc V_j\) be the set of types that would complete at least one such copy.
The conditional probability of avoiding all these types is
\(\exp(-q\sum_{y\in A}\nu_y)\), where \(q=b/a\).
Bounding the indicator of a possible completion by the number of completions on the remaining parts gives
\[
 \EE\left[q\sum_{y\in A}\nu_y\right]
 \le q^{k-|u|}D(u).
\]
Jensen's inequality bounds the avoidance probability below by
\(\exp(-q^{k-|u|}D_0)\).

These avoidance events are decreasing functions of independent Poisson counts.
For the two times one uses the counts present at just the first time, just the second time and both times, separately for each type.
Positive association gives a lower bound by the product of the individual probabilities.
There are at most \(2(2^{k-1}-1)\) events.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:tight}, lower bound]
Take an optimal packing of \(\cH_{>L}\) with value \(M\), and use the weights \(w_e\) of Lemma~\ref{lem:second}.
For each edge \(e\) select one type \(x\) of maximum rate by a fixed tie rule.
Consider the following requirements on a tuple of proposals in the upper population.
\begin{enumerate}
\item The individual of type \(x\) has birth time \(s\in[1/4,1/2]\) and birth variable at most \(a/b\).
Its first proposed death occurs at \(t\le s+1/r_x\) and has variable at most \(a/b\).
\item Each of the other prescribed individuals has a birth variable at most \(a/b\), is born before \(s\) and has no proposed death through \(s+1/r_x\).
\item At \(s\) and \(t\), the residual upper population permits no alternative copy through that individual of type \(x\), as in Lemma~\ref{lem:exclude}.
\end{enumerate}
All the distinguished proposals are accepted for the middle process.
The birth at \(s\) adds exactly one copy, and the death at \(t\) removes exactly one copy.
Other jumps in the intervening interval are allowed.
The prohibition of alternatives refers to the full hypergraph, including edges outside the packing.

Let \(Y\) be the sum of \(w_e\) over tuples satisfying all three requirements.
For each possible \(s\) the first requirement has intensity in \(ds\) equal to
\[
 a r_x\nu_x (1-\exp(-b))\,\frac{a}{b}\,ds .
\]
For \(y\in e\setminus\{x\}\) the intensity of admissible individuals in the second requirement is
\[
 \int_{-\infty}^s a r_y\nu_y\exp\big(-b r_y(s+1/r_x-v)\big)\,dv
 =\frac{a}{b}\nu_y\exp(-b r_y/r_x)
 \ge\frac{a}{b}\nu_y\exp(-b).
\]
By the multivariate Mecke formula the residual proposals have their original law, so Lemma~\ref{lem:exclude} applies conditionally on the inserted proposals.
Since \(1+R(e)\le (k+1)r_x\), we obtain
\[
 \EE Y\gtrsim_{k,a,b,D_0}
 \sum_{e\in\cH_{>L}} w_e r_x\nu(e)
 \gtrsim_{k,a,b,D_0} M ,
\]
where \(x\) in the sum is the selected type of \(e\).
Every tuple counted by \(Y\) contributes to \(Z\) in the upper population for the same packing.
Thus \(\EE Y^2\lesssim_{k,a,b}M+M^2\).
The second moment inequality proves the asserted probability bound.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:tight}, equivalence]
A compact set of integer-valued paths in \(J_1\) has a positive minimum separation between distinct jumps.
Indeed a convergent sequence, after time changes tending uniformly to the identity, eventually agrees exactly with its integer-valued limit.
Such a limit has finitely many jumps on the compact interval.
The integer-valued paths form a closed set, so the observation also applies to the integer-valued members of an arbitrary compact set.
The two unit jumps above are both visible in the parity process.
Tightness of either process therefore implies \eqref{eq:tail}.

Conversely, by Theorem~\ref{thm:hit} the probability that deleting all edges in \(\cH_{>L}\) changes the path is at most a constant times \(\FF(\cH_{>L})\).
Deletion here affects the count alone, leaving the population dynamics intact.
It remains to prove tightness for the retained edges at fixed \(L\).

List every upper individual of rate at most \(L\) present at zero and every proposed birth of such a type in \([0,1]\).
The independent Poisson counts in this list have means
\[
 \big(b/a+b r_x\big)\nu_x\le (b/a+bL)\nu_x .
\]
Let \(U\) count all tuples in the list of retained edge types, with no time restriction on coexistence.
Then \(\EE U\le (b/a+bL)^k\HH\).
The count path is bounded by \(U\), and at most \(kU\) individuals in the list can affect it.
Given the types and initial or newborn status of the list, the birth times of newborns are independent uniform variables.
For the relevant individuals one may generate proposed deaths on the entire unit interval at rates at most \(bL\), ignoring proposals before birth or after death.
For initial individuals the future proposal processes are independent of their past.
On \(U\le A\), the conditional probability of a proposal within \(\delta\) of an endpoint or of two distinct proposals within \(\delta\) of one another is \(O_{A,k,b,L}(\delta)\), including births among the proposals.
This follows by integrating the uniform densities and the first two factorial moment measures of the death proposals.
Taking \(A\) large and then \(\delta\) small confines both paths with arbitrarily high probability to finite sets of values and jump times separated from one another and the endpoints by \(\delta\).
The resulting sets of step functions are compact by subsequence selection of the jump times and values.
The uniform deletion bound completes the proof.
\end{proof}

\section{Tests without any degree or mass bound}\label{sec:unrestricted}

We now remove \eqref{eq:degreebound}. Large populations create
two separate issues. The number of copies at a fixed time may
escape to infinity. Even with arbitrarily large counts their
parity may be constant over the entire window. We give different
tests for these two observations.

For reference masses \(\lambda=(\lambda_x)\) write
\(\mathsf P(\mathcal G;\lambda)\) for the program
\eqref{eq:packing} on an edge set \(\mathcal G\), with capacities
\(\lambda(u)=\prod_{x\in u}\lambda_x\). This is the static program.
Define \(U_M\) on \(\cH\) with capacities
\[
 c_M(u)=
 \begin{cases}
 \nu(u),&0<|u|<k,\\
 \nu(u)/M,& |u|=k ,
 \end{cases}\qquad M\ge1.
\]
For part \(i\) and \(0<p\le1\) let \(Q_i(p)\) be the same
maximization on the full edge family with the capacities
\[
 c_{i,p}(u)=
 \begin{cases}
 p r_x\nu(u),&u\cap V_i=\{x\},\\
 B(u),&u\cap V_i=\varnothing .
 \end{cases}
\]
A subtuple containing the designated coordinate must appear at
a marked change of that coordinate. The other subtuples only
need to appear sometime during the window.

\begin{theorem}\label{thm:unrestricted}
Assume \eqref{eq:bounds}, with no bound on the degrees or masses.
Let \(J\) denote the number of jumps of the copy count on \([0,1]\).
Then
\begin{align}
 \EE[1\wedge(N_{\cH}(0)/M)]&\asymp_{k,a,b}1\wedge U_M ,
 \label{eq:init}\\
 \EE[1-(1-p)^J]&\asymp_{k,a,b}1\wedge\sum_{i=1}^k Q_i(p).
 \label{eq:marked}
\end{align}
Use \(0^0=1\).
For the independent stationary model with birth rates \(r_x\nu_x\)
and per-individual death rates \(r_x\), \eqref{eq:marked} also
holds for the jump count of \(N_{\cH}\bmod m\), uniformly for
integers \(m\ge2\).

For sequences of systems with common \(k,a,b\), count paths are
\(J_1\)-tight precisely when \eqref{eq:tail} holds and
\(\lim_{M\to\infty}\sup_n U_M=0\).
For the independent model, paths of residues modulo any fixed
\(m\ge2\) are \(J_1\)-tight precisely when \eqref{eq:tail} holds and
\begin{equation}\label{eq:parttest}
 \lim_{p\downarrow0}\sup_n\sum_i Q_i(p)=0.
\end{equation}
\end{theorem}

\begin{proof}
\emph{Initial size.}
For an optimal packing of mass \(U_M\) use the lower population
at zero and weight each individual tuple by
\(m_e/\nu(e)\le1/M\). Its weighted sum \(Z\) has mean comparable
to \(U_M\) and variance \(O_{k,a,b}(U_M)\). This is the static
version of Lemma~\ref{lem:second}. Sharing individuals of
types \(u\) costs at most a constant times
\(m(u)^2/\nu(u)\le m(u)\) in the second moment expansion.
Since \(Z\le N_{\cH}(0)/M\), Cauchy--Schwarz in the form
\(\EE[1\wedge Z]\ge(\EE Z)^2/\EE[Z+Z^2]\) proves the lower
bound for positive mass. For the upper bound write \(N_e\) for
the count at zero on edge \(e\) and set
\(m_e=\EE[N_e/(M+N_{\cH}(0))]\). For a proper subtuple
the sum of these weights is at most its probability of occurrence.
For a full edge the weight is at most \(\EE N_e/M\).
The upper population bounds both by constant multiples of the
capacities. The total weight is at least half the left side
of \eqref{eq:init}. This proof applies as well to independent
Poisson lists of means bounded above by \(C\nu_x\) for the
upper estimate, with constants depending on \(k,C\).

\emph{Marked changes.}
Assign independent Bernoulli marks of mean \(p\) to all birth
and death proposals, independently of the dynamics. The left side
of \eqref{eq:marked} is the chance of a marked jump.
For jumps in part \(i\), round the optimal dual of \(Q_i(p)\)
as in the proof of Theorem~\ref{thm:hit}.
Any marked change has a witnessing edge through the changing
individual. Its selected subtuple not containing that individual,
if used, must coexist in the upper process and hence costs
\(O(B(u))\) in probability. A selected subtuple containing the
changing type \(x\) requires a marked birth or death proposal at
\(x\) with all the other individuals present.
The expected number of such witnesses in the upper population
is \(O(p r_x\nu(u))\), using the proposal intensity \(b r_x\nu_x\)
for births and \(b r_x\) per living upper individual just before
a death proposal. This follows by integrating the intensities
and using the independent upper means. A middle death is counted
even if the upper individual survives the proposal.
Summing the cover proves the upper bound, also for residues.

For the lower bound fix \(i\). In a comparison process with
mean \(q\nu_x\) and death rate \(d r_x\), use tuples for which the
individual in part \(i\) is born with a mark during \([0,1]\)
and its companions are alive at that time. An optimal packing
for \(Q_i(p)\) gives the tuple weight \(m_e/(p r_x\nu(e))\),
where \(x\in e\cap V_i\). The total score has expectation
\(q^k d Q_i(p)\) and variance \(O_{k,q,d}(Q_i(p))\).
To see the variance claim use the shared individuals expansion
of Lemma~\ref{lem:second}. For \(x\in u\cap V_i\) the shared
birth time fixes the observation. The intensity of admissible
shared tuples is \(O(p r_x\nu(u))\), and the expected completion
weight is \(O(m(u)/(p r_x\nu(u)))\). If \(u\cap V_i=\varnothing\),
the latter weight is \(O(m(u)\ell_u/\nu(u))\).
By the double integral in Lemma~\ref{lem:interval},
\(\int\ell_u^2\,d\mu_u\lesssim \nu(u)/(1+R(u))\).
In either case the integral of the squared completion weight is
\(O(m(u)^2/c_{i,p}(u))=O(m(u))\). This proves the claim.

With the lower population, any such birth increases the
actual count. The second moment inequality gives the lower bound
for part \(i\), and taking the largest of the \(k\) bounds suffices.
For independent dynamics and residues use instead independent
Poisson life intervals at twice the birth intensity, with the
original lifetimes. Independently retain each interval with
probability \(1/2\), giving exactly the required process.
If there is a marked witnessing tuple in the doubled process,
choose one before revealing the retention bits. Retain its
designated birth, and condition on all bits except the \(k-1\)
companions. The resulting count increment is a multilinear
polynomial of these bits with coefficient one at their full
product, since the specified types determine one edge.
The alternating sum of the \(2^{k-1}\) values is therefore one
up to sign. At least one value is nonzero modulo \(m\).
The marked jump survives with conditional probability at least
\(2^{-k}\), proving \eqref{eq:marked}.

\emph{Fast edges.}
For the count, drop the third requirement in the proof of
Theorem~\ref{thm:tight}. The two changes now have absolute size
at least one. All first and second moment bounds used for these
two requirements are independent of the degrees.

For residues in the independent model, take the doubled interval
process again. Use the fast-edge score of Lemma~\ref{lem:second}
and the following restrictions. The fastest individual is born
in \([1/4,1/2]\), is retained and dies by \(1/r_x\) after birth.
The proposed companions live throughout the time from birth
to death of this individual. These restrictions retain a fixed
fraction of the first moment by the calculation in
Section~\ref{sec:jumps}. We additionally require the jumps to
be nonzero modulo \(m\) at both ends. To bound the expected
restricted score, apply Mecke's formula to each tuple before
averaging its retention bits. At its birth and death times \(s,t\)
the remaining retained populations have the law of
\(C+A,C+B'\), where \(C\) comprises common survivors and
\(A,B'\) are identically distributed and independent of each
other and of \(C\). This follows by splitting the stationary
Poisson life intervals into the three nonempty presence patterns.

Given the companions' bits \(\xi\), let \(f_\xi\) be the indicator
that adding the fastest individual changes the residue.
The death uses the same test on the background excluding that
individual. As both observations have the same companions,
the probability of both changes is
\[
 \EE_{C,\xi}\left[(\EE_A f_\xi(C+A))^2\right]
 \ge \big(\EE_{C,\xi,A} f_\xi(C+A)\big)^2
 \ge 2^{2-2k}
\]
by the multilinear argument. No independence of the two
observations is assumed. The doubled unrestricted score still
bounds the second moment. Thus in both problems two jumps at
distance at most \(1/L\) have probability at least a constant
times \(1\wedge\FF(\cH_{>L})\), forcing \eqref{eq:tail}.

\emph{Sufficiency for counts.}
Equation~\eqref{eq:init} characterizes initial tightness by
bounded truncation. At fixed \(L\) the candidate list in the proof
of Theorem~\ref{thm:tight} has independent Poisson counts of means
at most \(C_L\nu_x\). Its total number of slow candidate tuples
is tight by the upper estimate in \eqref{eq:init}, since the
restricted packing is no larger than \(U_M\).
Condition on this list, including the initial or newborn status.
The same separation and endpoint bounds as in that proof apply.
We may remove the fast edges at arbitrarily small cost by
Theorem~\ref{thm:hit} and \eqref{eq:tail}.

\emph{Sufficiency for residues.}
For nonnegative integer variables \(J\), uniform smallness of
\(\EE[1-(1-p)^J]\) as \(p\downarrow0\) is equivalent to
tightness, by truncation and the lower bound \(1-e^{-1}\) on
\(J\ge 1/p\). Thus \eqref{eq:parttest} is necessary.
For sufficiency again retain only slow edges at fixed \(L\).
List all individuals present at zero or born in the window.
Divide them by type and by three categories, namely initial
survivors throughout the window, initial individuals dying in the
window, and newborns. Call an individual in the last two categories
relevant if it belongs to at least one candidate edge in the list,
ignoring times. We show tightness of their number.

In part \(i\), mark each member of the last two categories with
probability \(p\) independently. Their marked Poisson means are
\(p\nu_x(1-e^{-r_x}+r_x)\le 2p r_x\nu_x\). In the other parts
use all candidates, of means at most \((1+L)\nu_x\).
A marked relevant individual exists exactly when these lists
support a tuple. The probability is at most \(C_{k,L}Q_i(p)\):
round the dual cover and bound each subtuple's appearance by
its product of means, at most \(C_{k,L} c_{i,p}(u)\).
The truncation argument just given proves the assertion about
the number of relevant individuals, summing over the parts.

Given the category list, initial deaths in the window have
conditional densities bounded by \(1+L\), since
\(r/(1-e^{-r})\le1+r\). Newborns have uniform birth times
and independent exponential durations of rates at most \(L\).
For two different relevant individuals the conditional probability
of a pair of changes within \(\delta\) is \(O_L(\delta)\).
For the two endpoints of a newborn interval it is bounded by
\(L\delta\). A change within \(\delta\) of either end of the
window has probability \(O_L(\delta)\) per individual.
First bounding the number of relevant individuals and then letting
\(\delta\) tend to zero proves tightness in the finite state space.
Finally \eqref{eq:tail} and Theorem~\ref{thm:hit} remove the
truncation to slow edges.
\end{proof}

The two tests cannot be interchanged. A single edge with two
types of mass \(n\) and rates \(n^{-3}\) has an initial count
tending to infinity in probability. With probability tending to one
no birth or death occurs in the window. Its residues are tight
for every fixed modulus. Example~\ref{ex:tame} below shows why
tightness of jump counts alone does not suffice.

\section{An explicit test for bipartite graphs}\label{sec:bip}

For \(k=2\), orient each edge from the faster type \(x\) to the slower type \(y\), breaking ties by a fixed order.
For \(L\ge1\) put
\begin{equation}\label{eq:phi}
 g_L(y)=\sum_{x\to y,\ r_x>L}r_x\nu_x,\qquad
 \Phi_L=\sum_{y\in V}\nu_y\min\{1+r_y,g_L(y)\}.
\end{equation}
A type can occur in both roles on different edges.
Let \(\Delta=\max_{x\in V}\sum_{y\sim x}\nu_y\).

\begin{proposition}\label{prop:bip}
For \(L\ge1\),
\[
 \frac{\Phi_L}{1+\Delta}\le\FF(\cH_{>L})\le3\Phi_L.
\]
In particular, under \eqref{eq:degreebound}, the condition in Theorem~\ref{thm:tight} is equivalent to \(\lim_{L\to\infty}\sup_n\Phi_{n,L}=0\).
\end{proposition}
\begin{proof}
The total weight of fast edges entering \(y\) is bounded by \(B(\{y\})\).
The full-edge constraints also bound it by \(3\nu_y g_L(y)\), since \(1+r_x+r_y\le3r_x\) on these edges.
Summing over the slower type proves the upper bound.

For each such edge assign preliminary weight
\[
 r_x\nu_x\nu_y\min\{1,(1+r_y)/g_L(y)\}.
\]
The denominator is positive whenever the edge occurs in the sum.
These weights satisfy every full-edge constraint, and the incoming weight at each type is at most its singleton capacity.
The outgoing weight at \(x\) is at most \(r_x\nu_x\Delta\).
Division by \(1+\Delta\) makes the weights feasible.
Their preliminary sum is \(\Phi_L\).
\end{proof}

The following examples use the same matching of \(n^2\) disjoint edges.
Each type has mass \(1/n\).
The coordinates evolve independently with birth rates \(r_x\nu_x\) and per-individual death rates \(r_x\).
Thus \(\HH=1\) and \(\Delta=1/n\).
Every rate is \(1/n\) except for designated left endpoints.
The expected number of jumps of the count on a single edge \(\{x,y\}\) in the unit interval is
\begin{equation}\label{eq:edgejumps}
 2(r_x+r_y)n^{-1}(1-\exp(-1/n)).
\end{equation}
Indeed, a birth or death changes the count exactly when the opposite type is occupied.

\begin{example}[Bounded expected jump count and failure of tightness]\label{ex:tame}
Give \(n\) left endpoints rate \(n\).
The expected total number of jumps is bounded by \eqref{eq:edgejumps}.
For every fixed \(L\ge1\) and \(n>L\) we have \(g_L(y)=1\) at the \(n\) affected right endpoints.
Hence \(\Phi_L=1\), and neither count nor parity is tight in \(J_1\).

At any fixed time the expected number of copies on the affected edges is \(1/n\).
The expected number of jumps on all other edges is \(O(1/n)\).
At each fixed finite collection of times, both observables therefore agree with their initial values with probability tending to one.
\end{example}

\begin{example}[Diverging expected jump count and constant paths]\label{ex:div}
Give a single left endpoint rate \(n^3\).
Its edge alone has expected jump count asymptotic to \(2n\).
Its right endpoint is present initially or born in the window with probability at most \(1/n+1/n^2\).
All other edges together have expected jump count \(O(1/n)\).
Thus the entire count path is constant with probability tending to one.
In \eqref{eq:phi} the contribution of the exceptional edge is at most \((1+1/n)/n\), and it vanishes once \(L\ge n^3\).
\end{example}

\smallskip
\noindent\textbf{Calculations for the opening examples.}
Write \(v=1/n\), \(p(a)=1-e^{-a}\) and \(L_n(w)=1-(1-w)^n\).
In Example~\ref{ex:tame} the chance of seeing an occupied fast pair
at a fixed time is \(L_n(p(v)^2)\). Let \(P_n\) be the chance of
seeing one at some time in \([0,1]\). Then
\[
 L_n\big(p(1+v)p(ve^{-v})\big)
 \ \le\ P_n\ \le\
 L_n\big(p(1+v)p(v+v^2)\big).
\]
Indeed, the number of fast individuals present initially or arriving
in the interval is Poisson with mean \(v+1\). At the slow endpoint
the corresponding mean is \(v+v^2\), and the mean number of initial
individuals surviving until time one is \(ve^{-v}\) by Poisson thinning.
One such survivor suffices whenever the fast endpoint is occupied
at some time. For the upper bound it suffices to require both endpoints
to be occupied at some times, possibly distinct. Independence across
the \(n\) pairs gives the displayed bounds. Both converge to
\(1-\exp(-p(1))\) since \(np(ve^{-v})\) and \(np(v+v^2)\) tend to one.

In Example~\ref{ex:div} let \(J\) count jumps of the total on \([0,1]\).
Equation~\eqref{eq:edgejumps} and a union bound give
\[
 \EE J=2vp(v)\big[n^3+v+2v(n^2-1)\big],\qquad
 \PP\{J=0\}\ge e^{-(v+v^2)}-4(n^2-1)v^2p(v).
\]
The exceptional edge cannot contribute if its slow endpoint stays
empty. The probability of any jump on the other edges is bounded
by their expected number of jumps. Substitution of \(n=100\) yields
the figures on the first page. The file \texttt{anc/matching.py}
checks these values with rational bounds for the exponentials.
The file \texttt{anc/check.py} tests finite cases of the bipartite
and mixed-difference estimates. Output logs accompany both programs.

\section{Signed observations and sparse encounters}\label{sec:coarse}

A coarse observation can detect many births and deaths without recording their locations.
We first identify the rate constraint imposed by tightness of such an observation.
We then show that the constraint forces the stability of sparse encounters at fixed times.

\subsection{A signed sum}
Let \(f_x\in\{-1,0,1\}\) be fixed charges on the types of a single system and write
\[
 C_f(t)=\cos\left(\frac{2\pi}{3}\sum_{x\in V}f_x X_x(t)\right),\quad
 R_f=\sum_{f_x\ne0}r_x\nu_x,\quad
 R_f(L)=\sum_{f_x\ne0,\ r_x>L}r_x\nu_x.
\]
We assume the visible types come in opposite pairs with equal reference mass and equal rate.
The intensities in \eqref{eq:bounds} may still distinguish the two signs.
The term \emph{visible} refers to \(f_x\ne0\).

\begin{proposition}\label{prop:coarse}
For a sequence of systems with \eqref{eq:bounds} and the stated pairing, the signed observations are tight in \(J_1\) if and only if
\begin{equation}\label{eq:coarse}
 \sup_n R_{f_n}<\infty,\qquad
 \lim_{L\to\infty}\sup_n R_{f_n}(L)=0.
\end{equation}
\end{proposition}

\begin{proof}
A proposed visible birth with variable at most \(a/b\) is accepted.
Given its unsigned pair and the past, its two signs are equiprobable, and at least one changes the cosine.
Thus the instantaneous intensity of jumps due to births is at least \(a R_f/2\).
Equivalently, one may thin the visible proposals predictably to obtain a Poisson process of this rate consisting entirely of jumps.
For example, retain the forced births of just one sign in each pair selected from the pre-birth residue to change the cosine.
The retention probability conditional on the past is constant.
Tightness of the paths implies tightness of their jump counts by the finite-valued compactness argument in Theorem~\ref{thm:tight}.
This proves \(R_f\le K\) uniformly for some \(K\).

For \(L\ge4\), count the proposed visible births of rate \(r_x>L\) in \([1/4,1/2]\) which are forced, change the cosine, and have first proposed death within \(1/r_x\) with variable at most \(a/b\).
Their expected number is at least \(c_1 R_f(L)\) for a constant \(c_1>0\) depending only on \(a,b\).
Discard one of these births if any other visible individual has a proposed birth or a proposed death during its short lifetime.
For this test count all proposed deaths of other individuals up to and including their deaths in the upper population.
These other events have total mean intensity at most \(b(1+b/a)R_f\).
By the Mecke formula at a proposed birth, ignoring the acceptance and sign tests in the upper bound for discards, their expected number of discards is at most
\(c_2 R_f(L)K/L\).
Each remaining proposal produces two visible jumps within \(1/L\).
The second moment of their number is bounded by that of a Poisson variable of mean \(bK\).
If the tail in \eqref{eq:coarse} does not vanish, the second moment inequality contradicts tightness.

For sufficiency, the probability that a visible upper individual of rate above \(L\) is present initially or born during the window is at most
\((b/(aL)+b)R_f(L)\).
For the remaining visible types the sum \(S\) of rates over upper individuals present initially has mean at most \((b/a)K\).
The number \(B_0\) of subsequent visible birth proposals of rate at most \(L\) has mean at most \(bK\).
Restrict to \(S+B_0\le A\), whose complement has probability \(O_{a,b,K}(1/A)\).
Conditional on the initial list and the proposed birth types and counts, the birth times are uniform, and independent death proposals on the whole window can be used at total rate at most \(b(A+LA)\).
The separation and endpoint estimate in the proof of Theorem~\ref{thm:tight} now applies.
Any actual visible jump is among these proposals except on the discarded event.
\end{proof}

\subsection{Sparse encounters in a binary partition}
At depth \(h\) use \(M=2^h\) cells indexed by binary strings of length \(h\).
An individual of class \(A\) carries one cell \(z\) and a sign \(s=\pm1\).
An individual of class \(V'\) carries an ordered pair of cells \((u,v)\) and a sign \(s=\pm1\), with charges \(s\) at \(u\) and \(-s\) at \(v\).
For this application \(V=A\cup V'\).
The reference masses are
\[
 \nu_{(z,s)}=\frac{\alpha_h}{2M},\qquad
 \nu_{(u,v,s)}=\frac{\beta_h}{2}\mathcal D_h(u,v).
\]
Here \(\mathcal D_h\) is a probability distribution with both marginals uniform, and types of zero mass are omitted.
Opposite signs have equal rates.
For fixed \(j\le h\) let
\[
 p_{h,j}=\mathcal D_h\{(u,v)\mid u\text{ and }v\text{ have the same first }j\text{ bits}\}.
\]
We assume
\begin{equation}\label{eq:critical}
 \frac{\alpha_h+\beta_h}{M}\longrightarrow0,\qquad
 \frac{\alpha_h\beta_h}{M}\longrightarrow\lambda\in(0,\infty),\qquad
 \lim_{j\to\infty}\limsup_{h\to\infty} p_{h,j}=0 .
\end{equation}
In particular both \(\alpha_h\) and \(\beta_h\) tend to infinity.

For a fixed prefix \(B\), including the empty prefix, let \(f_B\) be the total charge contributed to its cells by a single individual.
Thus \(f_B=s\one_{\{z\in B\}}\) for the first class and \(f_B=s(\one_{\{u\in B\}}-\one_{\{v\in B\}})\) for the second.
An encounter joins one individual of each class when \(z\in\{u,v\}\).
One may impose any additional deterministic restriction on their two types, including a sign restriction.
Write \(K_h\) for the resulting bipartite graph of types.
For each time \(t\) let \(\mathcal A_h(t)\) be the set of its living copies, distinguished by individual identity.

\begin{corollary}\label{cor:frozen}
Assume \eqref{eq:bounds} and \eqref{eq:critical}. Suppose also that
\(C_{f_B}\) is tight in \(J_1\) for every fixed prefix \(B\).
Then for every finite set \(T_0\inc[0,1]\),
\begin{equation}\label{eq:freeze}
 \PP\{\mathcal A_h(t)=\mathcal A_h(0)\text{ for all }t\in T_0\}
 \longrightarrow1 .
\end{equation}
Under the same hypotheses, the probability that the encounter count is constant on the entire unit interval tends to one if and only if
\begin{equation}\label{eq:philim}
 \lim_{L\to\infty}\sup_h\Phi_{h,L}=0
\end{equation}
for the graph \(K_h\).
The same equivalence holds for its parity.
\end{corollary}

\begin{proof}
Write \(w_x=1\wedge r_x\).
Proposition~\ref{prop:coarse} for the empty prefix gives
\(\sum_{x\in A}\nu_x w_x=O(1)\).
At depth \(j\) a pair whose cells have distinct prefixes contributes to two visible rate sums.
Summing the bounds for that finite collection of prefixes gives
\[
 \sum_{y\in V'}\nu_y w_y
 \le\beta_h p_{h,j}+O_j(1).
\]
After division by \(\beta_h\), first let \(h\) and then \(j\) tend to infinity.
The sum on the left is \(o(\beta_h)\).
The corresponding sum for \(A\) is \(o(\alpha_h)\).

For a type \(x\in A\), the mass of its neighbors is at most \(2\beta_h/M\), and for \(y\in V'\) it is at most \(2\alpha_h/M\).
Consequently
\[
 \sum_{\{x,y\}\in K_h}\nu_x\nu_y(w_x+w_y)
 \le \frac{2\beta_h}{M}\sum_{x\in A}\nu_x w_x
 +\frac{2\alpha_h}{M}\sum_{y\in V'}\nu_y w_y=o(1).
\]
Conditional on the initial population, a specified initial copy disappears by time \(t\le1\) with probability at most
\(\min\{1,bt(r_x+r_y)\}\).
The upper population bounds its type pair's expected initial count by \((b/a)^2\nu_x\nu_y\).
Thus the expected number of lost copies is \(o(1)\).
Stationarity of the count gives the same expectation for new copies.
A finite union bound proves \eqref{eq:freeze}.

Here \(\HH\le 2\alpha_h\beta_h/M\), and both maximum neighbor masses tend to zero.
Theorem~\ref{thm:tight} and Proposition~\ref{prop:bip} identify \eqref{eq:philim} with tightness of either process.
For integer-valued tight paths one may, outside an event of arbitrarily small probability, bound the separation of distinct jumps below by a fixed positive number.
A deterministic mesh finer than this separation detects any change, including a jump at the last endpoint.
Equation~\eqref{eq:freeze} on that mesh proves constancy with probability tending to one.
Conversely the initial counts are tight by their bounded expectations.
Constancy with probability tending to one implies tightness for both observables.
\end{proof}

\begin{example}[Fast pairs with a common prefix]\label{ex:prefix}
Let \(\alpha_h=\beta_h=\sqrt M\), draw \(u\) uniformly and obtain \(v\) by flipping each bit independently with probability \(1/4\).
Then \(p_{h,j}=(3/4)^j\).
Take \(m=\lfloor h/2\rfloor\) and
\[
 q_h=(3/4)^m-(3/4)^h .
\]
For \(h\ge1\) give precisely the pairs that agree on the first \(m\) bits and differ somewhere else rate \(1/q_h\).
All other types have rate \(1/\sqrt M\).
Take independent coordinates with \(b_x=r_x\nu_x\), \(d_x=r_x\).
Each fixed prefix eventually sees none of the fast pairs and has \(R_{f_B}\le 2\).
Hence all the coarse observations are tight.

Count encounters with \(z=u\) and opposite signs at \(z\).
For every fixed \(L\ge1\) and sufficiently large \(h\), the fast edges are directed from \(V'\) to \(A\).
For each \(x=(z,s)\in A\) the incoming sum in \eqref{eq:phi} is
\[
 g_L(x)=\frac{1}{q_h}\frac{\sqrt M}{2M}q_h
       =\frac{1}{2\sqrt M}.
\]
Therefore \(\Phi_{h,L}=1/2\).
Equation~\eqref{eq:freeze} holds, yet both the count and its parity fail to be tight.
\end{example}

\begin{example}[Dependence of the rate on a neighboring population]\label{ex:trigger}
The uniformity of \eqref{eq:bounds} matters even at product Poisson equilibrium.
Take \(M=n^2\) with \(n\) a power of two and \(\alpha_h=\beta_h=n\).
Choose \(u\) uniformly and let \(v\) differ from \(u\) in the first bit alone.
All second-class individuals have per-individual death rate \(n^{-2}\).
At a first-class cell \(z\), use rate one whenever a second-class individual with \(u=z\) is present and \(n^{-2}\) otherwise.
For each type use birth rate equal to the current death rate times its reference mass.
The rate multiplier is unchanged by a birth of that type.
Detailed balance therefore holds for the product of Poisson laws with means \(\nu_x\).
The ratio of the two possible rates at one first-class type is \(n^2\), which excludes uniform bounds of the form \eqref{eq:bounds}.

With probability \(1-O(1/n)\) the second class does not change on the unit interval, by its expected number of jumps.
The number \(J\) of cells with at least one second-class individual starting there at time zero is binomial with parameters \(n^2\) and \(1-\exp(-1/n)\).
In particular \(J/n\to1\) in probability.
Freeze the second class at its initial value and couple the other coordinates by the same proposals until the first second-class change.
The total mean first-class mass on occupied cells is \(J/n\).
On the remaining cells the expected number of jumps is at most \(2/n\).
The active first-class individuals form, conditional on \(J\), a stationary immigration and death process with immigration rate \(J/n\) and per-individual death rate one.
Its path law converges to that with immigration rate one, by coupling initial counts and births at the smaller rate.
The total number of jumps is tight and their separation is bounded away from zero in probability, by the same bounded-rate proposal estimate as in Proposition~\ref{prop:coarse}.
Every coarse signed observation is consequently tight.

Count all encounters with \(z=u\).
Cells with two or more second-class individuals at the same starting cell have expected number \(O(1)\).
The probability that any first-class individual visits such a cell in the frozen comparison is \(O(1/n)\) by counting the initial population and births there.
The encounter count thus has the nonconstant immigration and death limit just described.
\end{example}

\section*{Research direction, AI assistance and human review}
Rui Hao directed the research on the stability of encounter counts in the series Complex Geometry of Integers. He selected the two matching examples for the opening discussion and requested the accompanying computations and logs.

OpenAI's ChatGPT and Codex assisted with the mathematical arguments, proof checks, literature review, verification programs and preparation of the English manuscript. AI tools generated most of the text. The programs verify the numerical bounds in the opening examples and test finite instances of the bipartite and mixed-difference estimates.

Rui Hao has reviewed and understood parts of this work without independently checking every proof. He has authorized public posting of this version.

\smallskip
\noindent\textit{Rights notice.} HEX NOAI 1.0. No permission is granted to use this manuscript for training or fine-tuning AI models without the rights holder's express written consent.

\end{document}